\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array,xcolor,fancyhdr}
\usepackage{tikz}
\definecolor{ink}{HTML}{125867}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink,pdftitle={Exact extensions of five group-developed K(3,3)-free matrices of order 24},pdfauthor={Aze-Sh},pdfsubject={Research report on fixed binary matrices},pdfkeywords={combinatorics, Zarankiewicz, matrix extensions, Lean 4}]{hyperref}
\newcommand{\file}[1]{\texttt{#1}}
\newtheorem{theorem}{Theorem}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Exact extensions of five group-developed\\[3pt]
$K_{3,3}$-free matrices of order 24\par}
\vspace{10pt}
{\large Aze-Sh\par}
\vspace{2pt}
{\small Research report \enspace\textperiodcentered\enspace 28 December 2026 \enspace\textperiodcentered\enspace \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\end{center}

\begin{abstract}
We classify binary matrices whose rows are the left translates of a ten-element subset of a group of order 24 and which contain no all-one $3\times3$ submatrix. Two exhaustive computations give five classes under independent row and column permutations, or four up to transposition. For each representative, a packing of four-element sets determines the exact maximum weight after adding any number of columns. For one square, 228 extra columns give a maximum of 1,152 ones, while 228 extra rows give 1,140. The column advantage is positive at exactly 301 widths. Lean verifies the bounds and constructions for all widths on the five specified squares. The group enumeration is checked separately.
\end{abstract}

\section{The two questions}
A binary matrix is \emph{admissible} if any three distinct rows have at most two common one-positions. Equivalently, any three distinct columns have at most two common rows. The two colour classes of the associated bipartite graph are the row and column indices. Its forbidden subgraph is $K_{3,3}$.

The unrestricted problem asks for the maximum number of ones in an admissible matrix of prescribed dimensions. Davies~\cite{davies23,davies} gives bounds through order 23 and reports a computer-assisted proof that a cyclic $24\times24$ example with 240 ones is optimal. Here we fix the entire starting square. The added columns may be arbitrary and may repeat if admissibility is preserved.

For a group $G$ of order 24 and a ten-element subset $S\subset G$, define the matrix $M(G,S)$ by
\[
 M(G,S)_{g,h}=1 \quad\Longleftrightarrow\quad g^{-1}h\in S .
\]
Every row and column has degree ten. We ask which of these matrices are admissible up to arbitrary row and column permutations, and how many ones can then be added in $k$ further columns.

\begin{theorem}\label{class}
The admissible developments $M(G,S)$ have exactly five classes under independent permutations of the two parts. Call their representatives A, B, C, D and E. Transposition interchanges C and D and preserves the other three classes.
\end{theorem}

The proof of Theorem~\ref{class} is computational. Section~\ref{catalogue} gives the enumeration and separating invariants. The independent extension formula below can be verified for each concrete square without assuming that the list is complete.

For A to D use the coordinate set $C_3\times C_4\times C_2$ with label $8a+2i+j$ for $(a,i,j)$, multiplication as in Section~\ref{catalogue} and actions $00,00,10,10$, respectively. For E use $C_3\times C_8$ with labels $8a+i$. The following seeds specify all five squares in row and column order $0,\ldots,23$.
\begin{center}\small
\begin{tabular}{@{}ll@{\qquad}ll@{}}
A & $0,5,6,7,8,13,14,15,17,18$ & B & $0,3,5,6,9,13,16,17,18,19$\\
C & $0,3,5,6,10,11,12,13,16,18$ & D & $0,2,3,5,11,12,13,14,16,18$\\
E & $0,1,2,3,6,10,14,16,17,19$ &&\\
\end{tabular}
\end{center}

\newpage
\section{Exact answers for a fixed square}
For an admissible starting square $M$ in this family, let $w_M(k)$ denote the largest total number of ones after adding $k$ columns. The initial 240 ones are included. For $F,k\ge0$ write
\[
 \Phi_F(k)=240+2k+
   \min\left\{2k,\ k+F,\ \left\lfloor\frac{1168+2k}{3}\right\rfloor,\ 1168\right\}.
\]
\begin{theorem}\label{exact}
For every integer $k\ge0$ and $M$ one of the five specified representatives, $w_M(k)=\Phi_F(k)$ with the following parameters. The last column gives the corresponding parameter for adding rows to the same square.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Square & Admissible four-sets & $F$ for columns & $F$ for rows\\
\midrule
A &426&252&252\\
B &594&228&228\\
C &330&228&216\\
D &330&216&228\\
E &378&162&162\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
Here $F$ is the greatest number of weight-four columns that can be adjoined simultaneously. In particular the number of individual choices need not predict the maximum number of compatible choices. The starting matrices are supplied both as binary arrays and as Lean constants. Sections~\ref{packing} and~\ref{proof} prove the theorem.

\begin{figure}[h]
\centering
\input{orientation.tex}
\caption{The teal cells in C are ones. The right panel plots $\Phi_{228}(k)-\Phi_{216}(k)$ for $0\le k\le549$. OpenAI Codex generated the vector drawing from the checked matrix and the exact formulas using the supplied script.}\label{gap}
\end{figure}

The largest difference for square C is twelve and occurs for $228\le k\le484$. It is positive exactly for $217\le k\le517$. In particular 228 new columns give a maximum total of 1,152 and 228 new rows give 1,140. Both examples are supplied. Across the five classes the largest possible difference at any fixed width is 90, attained by A and E for $252\le k\le412$.

The cyclic square with rows $i+\{0,1,2,3,5,8,11,13,17,18\}$ modulo 24 belongs to class E. The file \file{Transfer.lean} verifies the two permutations for this identification.

\newpage
\section{The classification}\label{catalogue}
\subsection{Covering the groups}
There are fifteen isomorphism types of group of order 24~\cite{burnside}. We use fifteen explicit multiplication tables. The verifier checks associativity on all ordered triples, that every table row is a permutation, the identity, and the orders of the elements. Their fifteen signatures are distinct, where a signature consists of the multiset of element orders and the number of ordered commuting pairs. The classical count then proves coverage.

Twelve tables come from a cyclic group of order three acted on by an order-eight group $H$. For $C_8$ and $C_2^3$ take the trivial action or one specified nontrivial action. For $C_4\times C_2$ and the dihedral group $D_8$ of order eight use the trivial action or the two character choices displayed below. For the quaternion group $Q_8$ use the trivial action or a fixed nontrivial action. The remaining tables are those of $A_4\times C_2$, $S_4$ and $\mathrm{SL}(2,3)$.

For the semidirect products, the table entries use
\[
 (a,h)(b,t)=\bigl(a+(-1)^{\chi(h)}b,\ ht\bigr).
\]
For $C_4\times C_2,D_8,Q_8$, write $h=x^iy^j$ with $0\le i<4$, $0\le j<2$. The label $uv$ means $\chi(h)=ui+vj\bmod 2$. In the cyclic and elementary abelian cases use the parity of the exponent or the first binary coordinate, respectively, for label $10$.

\subsection{Counting normalized seeds}
Replacing $S$ by $s^{-1}S$ for $s\in S$ only permutes the rows, so we may require $1_G\in S$. There are $\binom{23}{9}=817\,190$ normalized seeds per table. Counts below refer to normalized seeds in the specified tables. A single matrix can have many such descriptions.
\begin{center}\small
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
$H$ or group & $\chi$ & A & B & C & D & E & Total\\
\midrule
$C_8$&00&0&0&0&0&40&40\\
$C_4\times C_2$&00&40&80&0&0&0&120\\
$C_4\times C_2$&10&120&0&240&240&0&600\\
$C_4\times C_2$&01&120&120&0&0&0&240\\
$D_8$&10&0&120&0&0&0&120\\
$Q_8$&00&120&0&0&0&80&200\\
$Q_8$&10&360&240&240&240&0&1080\\
$S_4$&--&60&60&0&0&0&120\\
$\mathrm{SL}(2,3)$&--&0&0&0&0&80&80\\
\midrule
Total&&820&620&480&480&200&2600\\
\bottomrule
\end{tabular}
\end{center}
The six omitted tables have no admissible seed. They are the other action on $C_8$, both actions on $C_2^3$, the other two actions on $D_8$, and $A_4\times C_2$.

\newpage
\subsection{Two exhaustions and the equivalence certificates}
The first enumeration generates each ten-set containing the identity by choosing the other nine elements in increasing order. If two rows share six columns, these columns contain 60 ones but have room for at most $2\cdot6+22\cdot2=56$. This gives a preliminary rejection test. For the remaining seeds the program tests all triples of rows containing the identity. Simultaneous left multiplication permutes the rows and columns and moves any prescribed row to the identity.

The second program scans all odd masks on 24 bits of population ten. Column $h$ has support $hS^{-1}$. The program constructs these supports and checks every triple of columns containing the identity, using the same transitivity argument. It uses no preliminary pair bound. Each program checks 12,257,850 seeds, and the two retained lists agree exactly in every table.

For each of the 2,600 retained seeds the certificate specifies a representative, a permutation of the rows, and a permutation of the columns. The verifier compares all 576 entries after applying the permutations. It also checks one map for each transposed representative. Thus at most five classes remain. To separate them use the pair $(a,b)$, where $a$ counts the four-element supports that individually give an admissible new column, and $b$ counts unordered pairs of rows for which exactly three other rows give an empty triple intersection. These are invariants of independent row and column permutations.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
& A & B & C & D & E\\
\midrule
$a$ &426&594&330&330&378\\
$b$ &0&0&192&0&216\\
\bottomrule
\end{tabular}
\end{center}
The signatures are pairwise distinct. All classes are represented in the normalized lists. This proves Theorem~\ref{class}. In particular, the multiplicities in the seed table play no role in distinguishing the classes.

\section{Packing the remaining triples}\label{packing}
Fix one representative $M$. For each triple $T$ of row indices let $\lambda_T$ be the number of old columns containing that triple, and put $c_T=2-\lambda_T$. The capacities are nonnegative and their sum is
\[
 C_0=2\binom{24}3-24\binom{10}3=1168.
\]
A list of new columns is admissible precisely when every triple occurs in at most $c_T$ of their supports. Each given representative admits a column of weight four on rows $\{0,1,4,5\}$ in the supplied labelling. None admits a column of weight five. The latter statement is checked for every one of the $\binom{24}5=42\,504$ five-sets, rejecting a candidate as soon as a triple of capacity zero is detected. This also rules out larger supports.

\newpage
\subsection{Matching integer certificates}
Write $\mathcal B$ for the four-sets $B$ whose four triples all have positive capacity. For each such $B$, a nonnegative integer $x_B$ specifies the number of copies to include. To prove that exactly $F$ columns of weight four can coexist, we provide two finite objects. The first has
\[
 \sum_{B\in\mathcal B}x_B=F,\qquad
 \sum_{B\supset T}x_B\le c_T\quad\text{for every triple }T.
\]
The second consists of a positive integer $d$ and nonnegative integers $p_T$ satisfying
\[
 \sum_{T\subset B,\ |T|=3}p_T\ge d\quad(B\in\mathcal B),\qquad
 \sum_T c_T p_T=dF .
\]
Every feasible packing of $f$ four-sets then satisfies $df\le\sum_Tc_Tp_T=dF$, by counting prices over incidences between sets and triples. The certificates have the following sizes.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
& A&B&C&D&E\\
\midrule
Four-set maximum $F$ &252&228&228&216&162\\
Price scale $d$ &4&4&4&2&1\\
Triples with positive price &744&840&192&180&162\\
Total price with capacities &1008&912&912&432&162\\
\bottomrule
\end{tabular}
\end{center}
For A and B a particularly simple price vector suffices. Give price one to every triple occurring in an admissible four-set and zero to all others. For E the 162 positive prices are all one. The individual certificates in \file{packing.json} can be checked by integer operations. Linear and mixed-integer optimization were used only to find candidate certificates.

\section{All widths from one packing}\label{proof}
The following argument works whenever there are at least two rows, all feasible new columns have size at most four, and the total residual capacity is $C_0$. Let $W$ count only the new ones, and let $f$ of the $k$ new supports have size four. Each support of size $b\le4$ consumes $\binom b3$ units of triple capacity. The inequalities $b\le2+\binom b3$ and $3b\le8+\binom b3$, together with $f\le F$, give
\[
 W\le4k,\qquad W\le3k+F,\qquad W\le2k+C_0,\qquad 3W\le8k+C_0.
\]
These are exactly the four terms in the asserted upper bound.

\newpage
For equality put
\[
 g=\min\left\{2k,\ k+F,\ \left\lfloor (C_0+2k)/3\right\rfloor,\ C_0\right\},
 \qquad f=\max(0,g-k),\qquad t=g-2f .
\]
Then $f\le F$, $t\ge0$ and $f+t\le k$. Also $4f+t=g+2f\le C_0$. Indeed if $g\le k$ this follows from $g\le C_0$, and otherwise it follows from $3g\le C_0+2k$.

Take $f$ supports from an optimal four-set packing. They use $4f$ units. As long as any capacity remains, one can add a triple having a positive residual capacity. A column consisting of that triple uses exactly one unit of capacity and affects no other triple. Add $t$ such columns and fill the remaining $k-f-t$ positions with any repeated pair. The result has
\[
 W=4f+3t+2(k-f-t)=2k+g .
\]
Adding the original weight 240 proves Theorem~\ref{exact}. The formula is invariant under the permutations in the equivalence certificates. Adding rows is equivalent to adding columns to the transpose, and the ranges in Figure~\ref{gap} follow from the floor function.

\section{Reproducibility}
The \href{https://github.com/Aze-Sh/group24-extensions/releases/tag/v1.0.0}{versioned archive} includes both searches, all tables, permutations and certificates, the five squares and three optimal extensions. Extract the full bundle. With Python 3.10 or later and a C++20 compiler, run these commands in \file{computation}.
\begin{quote}\small
\verb|python3 -B Verify.py --portable|\\
\verb|python3 -B PackingCheck.py|\\
\verb|python3 -B Examples.py|\\
\verb|python3 -B Seeds.py|
\end{quote}
These check the classification and its 2,600 permutation pairs, verify the packing and price certificates, reconstruct the examples, and match the printed seeds to the square data.

The \href{https://github.com/Aze-Sh/group24-extensions}{Lean project} proves Theorem~\ref{exact} for the five explicit squares. The statements in \file{Challenge.lean} specify both the universal bounds and attaining extensions. Their proofs in \file{Solution.lean} are \file{Order24.columns}, \file{rows}, \file{gap} and \file{at228}. Theorem~\ref{class} relies on the separate computation and the classical group count.

\paragraph{Provenance.}
Aze-Sh initiated the project and maintains the release. OpenAI Codex developed the arguments, programs, Lean proofs, figure and text. This report has not undergone independent human review.

\end{document}